\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Exact diffraction ambiguity for finite families of source lines in gravitational thin lensing}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small teller.lin@outlook.com\\\small ORCID: 0009-0004-1291-515X}
\hypersetup{pdfauthor={Lin Tao}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In the scalar thin-lens wave-optics model, two different nonnegative
smooth compact lenses of identical finite mass can have the same
full complex amplification at every frequency for an entire line
of source positions. The comparison uses common distances, source
coordinates, and absolute phase, and keeps the exterior logarithmic
potential unchanged. A transverse change of integration variable
preserves the conditional delay distribution on each fibre. The two
lenses also share three noncaustic geometric images on a fixed
source interval. On that interval a small transverse source offset
separates the same lenses by a complex amplitude difference
proportional to the product of the offset and the lens perturbation,
uniformly on a finite frequency band. A separate flat-core
construction gives exact complex equality on any finite family
of concurrent source lines with arbitrary real orientations.
On a fixed frequency band and source disk its exact zero set is
precisely the prescribed lines. These results do not assert
uniqueness with transverse data, thick-lens equivalence, or
detectability by present instruments.
\end{abstract}

\section{Calibrated thin-lens model}

Fix the lens redshift, angular-diameter distances, and common
angular and time units of a weak-field thin lens. Use dimensionless
lens-plane coordinates \({\bf x}=(x,y)\), unlensed source position
\((s,b)\), and surface convergence \(\kappa=\Sigma/\Sigma_{\rm cr}\).
Fix the logarithmic convention and delay by
\begin{equation}
 \psi_\kappa({\bf x})=\frac1\pi\int_{\mathbb R^2}
       \kappa({\bf z})\log|{\bf x}-{\bf z}|\,d^2{\bf z},
 \qquad
 \tau_\kappa({\bf x};s,b)=\tfrac12[(x-s)^2+(y-b)^2]-\psi_\kappa({\bf x}).
 \label{eq:delay}
\end{equation}
In particular, \(\Delta\psi_\kappa=2\kappa\). For physical observed
frequency \(f>0\), put \(w=2\pi ft_*\), where \(t_*>0\) is the same
distance and redshift conversion for both lenses. The calibrated
complex response is the Fresnel integral defined by Abel damping,
\begin{equation}
 F_\kappa(w;s,b)=\frac{w}{2\pi i}\lim_{\eta\downarrow0}
 \int_{\mathbb R^2}e^{iw\tau_\kappa({\bf x};s,b)}
                       e^{-\eta|{\bf x}|^2}\,d^2{\bf x}.
 \label{eq:fresnel}
\end{equation}
It is \(1\) at zero lens, by the Gaussian Fresnel integral. The
negative-frequency response for a real waveform is the complex
conjugate. No additive delay, separate earliest-arrival convention,
source fit, or intensity reduction is used. This scalar transfer
function is the standard weak-field thin-lens observable in
wave-optics gravitational lensing \cite{tn}.

\begin{theorem}\label{thm:main}
There is a radial nonnegative \(\kappa_0\in C_c^\infty(\mathbb R^2)\)
and a smooth family of nonnegative \(\kappa_\epsilon\), for
\(|\epsilon|\le\epsilon_0\), such that every \(\epsilon\ne0\) gives a
distinct lens of the same finite mass with the same exterior log
potential. The calibrated responses satisfy
\[
 F_{\kappa_\epsilon}(w;s,0)=F_{\kappa_0}(w;s,0)
 \qquad(w>0,\ s\in\mathbb R).
\]
For \(1/4\le s\le1/3\) the two lenses have the same three
nondegenerate images, including positions, delays, signed
magnifications and Morse data. There are constants \(b_0,c,C>0\)
such that whenever \(0<|b|\le b_0\), \(1\le w\le2\), and
\(1/4\le s\le1/3\),
\[
   c|\epsilon b|\ \le\
   |F_{\kappa_\epsilon}(w;s,b)-F_{\kappa_0}(w;s,b)|
   \ \le\ C|\epsilon b|.
\]
The identity for all \(s\) is mathematical in the planar
model; its physical use is limited to its paraxial angular regime.
\end{theorem}

\section{A nonnegative compact lens and a redistribution}

Choose a radial \(\kappa_0\) equal to \(2\) for \(r\le1\),
smoothly decreasing with \(0<\kappa_0<2\) on \(1<r<6/5\), and
zero for \(r\ge6/5\), with flat joins. If
\(m(r)=2\int_0^r\kappa_0(t)t\,dt\), radial Poisson calculus gives
\(\psi_0'=m(r)/r\). Thus, with \(M=m(6/5)=\pi^{-1}\int\kappa_0\),
the exterior potential in \eqref{eq:delay} is exactly \(M\log r\);
the angular mean of \(\log|{\bf x}-{\bf z}|\) is \(\log r\)
for \(|{\bf z}|<r\). In the core \(\psi_0=r^2+C_0\) for a
fixed constant \(C_0\). Define \(T_0(x,y)=\tfrac12r^2-\psi_0(x,y)\).
It is even in \(y\); in the core \(T_0=-r^2/2-C_0\) and
\(\partial_yT_0=-y\).

Take a nonzero nonnegative \(h\in C_c^\infty(\mathbb R^2)\),
even in \(y\), supported in the two disks of radius \(1/100\)
about \((0,\pm1/2)\). For small \(|\epsilon|\), set
\begin{equation}
 \Phi_\epsilon(x,y)=(x,y+\epsilon h(x,y)),\quad
 T_\epsilon=T_0\circ\Phi_\epsilon^{-1},\quad
 \psi_\epsilon=\tfrac12r^2-T_\epsilon,\quad
 \kappa_\epsilon=\tfrac12\Delta\psi_\epsilon .
 \label{eq:phi}
\end{equation}
Choose \(\epsilon_0\) with
\(1+\epsilon\partial_yh\ge1/2\) for \(|\epsilon|\le\epsilon_0\).
Each vertical line is mapped increasingly and onto itself, and
the full inverse is smooth. An injective map equal to the identity
outside the two patches maps their union onto itself, so
\(\delta\psi=\psi_\epsilon-\psi_0\) is compactly supported there.
It goes to zero in \(C^2\) by smooth dependence of the inverse.
Since the original density equals \(2\) on the patches, decrease
\(\epsilon_0\) so that \(\kappa_\epsilon\ge1\) there; elsewhere
\(\kappa_\epsilon=\kappa_0\). The total density therefore remains
nonnegative and smooth. Its mass change is zero by integration of
\(\Delta\delta\psi\).

This construction keeps the \emph{absolute} potential convention:
distributional integration by parts and
\(\Delta\log|{\bf x}-{\bf z}|=2\pi\delta_{\bf x}({\bf z})\) show that
\[
 \frac1\pi\int_{\mathbb R^2}
   \tfrac12\Delta_{\bf z}\delta\psi({\bf z})\log|{\bf x}-{\bf z}|
      \,d^2{\bf z}=\delta\psi({\bf x}).
\]
The actual potential of \(\kappa_\epsilon\) is precisely
\(\psi_\epsilon\). For any small \(\epsilon\ne0\), a point with
\(h>0\) in the core has \(y\ne0\) and
\((y+\epsilon h)^2\ne y^2\), so the core formula makes
\(T_0(\Phi_\epsilon({\bf x}))\ne T_\epsilon(\Phi_\epsilon({\bf x}))\).
A nonzero smooth compact difference of potentials cannot be
harmonic everywhere. Thus the densities differ. Their supports
are the same centered disk; any rigid transformation mapping
one to the other would preserve that disk and thus fix its
center, but the radial baseline is invariant under all such
rotations and reflections. There is no mass sheet or change
of coordinates applied to the physical source or observer.

For these lenses the limit \eqref{eq:fresnel} exists. On a
sufficiently large exterior, with a smooth radial cutoff,
\(\nabla\tau={\bf x}-(s,b)-M{\bf x}/r^2\) is nonzero.
The vector \(V=\nabla\tau/|\nabla\tau|^2\) is \(O(r^{-1})\) and
each derivative gains a power of \(r^{-1}\). Apply
\(V\cdot\nabla e^{iw\tau}=iw e^{iw\tau}\) and integrate by
parts twice. Since \(\partial^k e^{-\eta r^2}=O(r^{-k})\)
uniformly for \(\eta>0\) on the exterior, the transformed
integrand has the integrable bound \(O(r^{-4})\), and dominated
convergence applies. Compact terms are ordinary integrals.
This argument is uniform on compact source rectangles and
frequency bands away from zero. In the comparison the
potentials, hence phases, coincide outside the patches for
every source. The difference is therefore an ordinary
compact integral; changing its variable does not require
transforming the Abel damping on an unbounded domain.

\section{Exact degeneracy and shared geometric images}

The delay for the modified lens is
\(T_\epsilon(x,y)-sx-by+(s^2+b^2)/2\).
Change variables by \(\Phi_\epsilon\) in its contribution to the
compact difference, using a common domain enclosing the two
patches. At \(b=0\),
\begin{equation}
 F_{\kappa_\epsilon}(w;s,0)-F_{\kappa_0}(w;s,0)
 =\frac{\epsilon w}{2\pi i} e^{iws^2/2}
   \int_{\mathbb R^2}e^{iw(T_0(x,y)-sx)}\partial_yh(x,y)\,dx\,dy
 =0.
 \label{eq:onaxis}
\end{equation}
For each \(x\), the phase is even and \(\partial_yh\) is
odd in \(y\). In fact the same cancellation holds against a
test function of the delay at fixed \(x\). Thus the conditional
delay distribution on each vertical fibre is preserved, not
merely an integrated delay histogram evaluated for one source.
Changing \(s\) on the line does not remove the cancellation.

For \(s\ne0\) the radial lens equation
\(f(r)(x,y)/r=(s,0)\), with \(f(r)=r-m(r)/r\), puts every
critical point on the horizontal axis, and the origin is
not critical. In the core \(f(r)=-r\). In the transition
annulus,
\[
 f(r)\le r-2/r\le \frac65-\frac{2}{6/5}=-\frac7{15}<-\frac13 .
\]
Outside \(6/5\), \(f(r)=r-M/r\) strictly increases from below
\(-1/3\) to infinity. For \(s\in[1/4,1/3]\) exactly one
core solution is \(x=-s\). There are two exterior solutions,
one on the negative axis with \(f(r)=-s\), the other on the
positive axis with \(f(r)=s\). The Hessian eigenvalues are
\(f'(r)\) and \(f(r)/r\). They are both \(-1\) in the core;
the exterior radial eigenvalues are positive and the
tangential eigenvalues have signs \(-\) and \(+\), respectively,
all bounded away from zero on this source interval. The images
are a maximum, saddle and minimum. At \(b=0\) the entire delay
is pulled back by \(\Phi_\epsilon^{-1}\) because the map fixes
\(x\). It sends critical points bijectively and is the identity
in their neighborhoods, making positions, absolute delays,
Hessians and therefore signed magnifications identical.
Equation \eqref{eq:onaxis} is exact before stationary phase.

\section{A transverse break in the actual complex response}

Let \(\mathcal A_\epsilon\) be the difference of the complex
amplifications with only the common unit-modulus factor
\(e^{iw(s^2+b^2)/2}\) removed. The compact formula is
\begin{equation}
 \mathcal A_\epsilon(w;s,b)=\frac{w}{2\pi i}\int_{\mathbb R^2}
 e^{iw(T_0-sx)}\!
 \left[e^{-iwb(y+\epsilon h)}(1+\epsilon\partial_yh)
                   -e^{-iwby}\right]dx\,dy .
 \label{eq:exactdiff}
\end{equation}
The bracket vanishes off the patches. At \(b=0\) the value
is zero. Differentiating at zero gives the factor
\[
 (y+\epsilon h)(1+\epsilon\partial_yh)-y
   =\epsilon\partial_y(yh)+\epsilon^2h\partial_yh .
\]
The last term integrates to zero by parity. Compact
integration by parts in the first term yields
\begin{equation}
 \partial_b\mathcal A_\epsilon(w;s,0)=
    -\frac{\epsilon w^3}{2\pi i}
    \int_{\mathbb R^2} y h\,\partial_yT_0\,
                       e^{iw(T_0-sx)}\,dx\,dy .
 \label{eq:exactderiv}
\end{equation}
On the patches \(yh\,\partial_yT_0=-y^2h\).
Put \(A_h=\int y^2h\,dx\,dy>0\). The phase without \(w\)
equals \(-1/8-C_0\) at both patch centers.
For \(1\le w\le2\), \(1/4\le s\le1/3\),
\(|x|\le0.01\), and \(||y|-0.5|\le0.01\), the difference
between \(w(T_0-sx)\) and its center value has magnitude
less than \(0.1\). Factoring out the center phase thus
bounds the real part of the remaining \(y^2h\) integral
below by \(\cos(0.1)A_h\). The derivative in
\eqref{eq:exactderiv} has magnitude at least
\(c_1|\epsilon|\), where \(c_1=\cos(0.1)A_h/(2\pi)>0\),
uniformly on the band and source interval.

To control the exact nonlinear remainder, reduce
\(\epsilon_0\) so that \(|\epsilon|\|h\|_\infty\le0.1\).
Then \(|y|\le0.51\) and \(|y+\epsilon h|\le0.61\)
on the support. For \(|b|\le1\), the bound
\(|e^{-iwb\epsilon h}-1|\le2|\epsilon|h\), followed by
the difference of the two squares, gives
\begin{align*}
 &\left|(y+\epsilon h)^2(1+\epsilon\partial_yh)
                  e^{-iwb(y+\epsilon h)}
      - y^2e^{-iwby}\right|\\
 &\hspace{28mm}\le |\epsilon|(3h+|\partial_yh|).
\end{align*}
It follows from \eqref{eq:exactdiff} that
\[
 \sup_{|b|\le1}|\partial_b^2\mathcal A_\epsilon|
 \le M_h|\epsilon|,\qquad
 M_h=\frac4\pi\int_{\mathbb R^2}(3h+|\partial_yh|)\,dx\,dy .
\]
Taylor's integral remainder with
\(b_0=\min\{1,c_1/M_h\}\) gives
\(|\mathcal A_\epsilon|\ge(c_1/2)|\epsilon b|\)
throughout the stated band and interval. The derivative
formula also gives an upper bound of order \(|\epsilon|\)
at zero; the same remainder yields the asserted upper
bound. This proves Theorem~\ref{thm:main} for the modulus of
the true complex difference, since the removed phase was
known and common, not fitted separately.

\section{Any finite set of concurrent source lines}
\label{sec:lines}

The next result uses a different pair, with a flat centered delay
in the unperturbed core. The three-image statement in
Theorem~\ref{thm:main} is not an assumption or conclusion here.
Write the common source coordinates as \({\bf s}=(s,b)\).

\begin{theorem}\label{thm:lines}
Given any finite nonempty family of distinct unoriented lines
\(L_i\) through the common source origin, there are distinct
nonnegative lenses \(\kappa_+,\kappa_-\in C_c^\infty(\mathbb R^2)\)
of the same finite mass, with identical absolute exterior
log potential, not related by a rigid motion. Their full complex
responses agree at every \(w>0\) and all sources in
\(\bigcup_iL_i\). On \(1\le w\le2,\ |{\bf s}|\le1\), the zero set
of the difference is exactly that union (intersected with the
source disk). In particular, there is a fixed off-line source
neighborhood throughout which the same pair has a strictly
positive separation on the entire frequency band. The lines may
have arbitrary real orientations; this result is not about
independently offset affine lines.
\end{theorem}

\begin{proof}
Take the radial baseline \(\kappa_*(r)=1\) for \(r\le1\),
smoothly positive and decreasing to \(0\) on \(1<r<6/5\), with
flat joins and zero beyond. The same radial calculation as for
\(\kappa_0\) gives \(\psi_*(r)=r^2/2+C_*\) in the core and
\(\psi_*=M_*\log r\) outside \(6/5\), where
\(M_*=\pi^{-1}\int\kappa_*>0\). Thus \(T_*=\tfrac12r^2-\psi_*\)
is a constant \(t_0=-C_*\) throughout the core, where the
projected density has the positive margin \(1\).

Let \(\nu_i\) be a unit normal to the \(i\)-th line,
\(\sigma_0=1/8\), \(v_i=\sigma_0 3^{-i}\nu_i\), and
\(a_J=\sum_{i\in J}v_i\) for \(J\subseteq\{1,\ldots,n\}\).
Then \(|a_J|<1/16\). In a difference of two distinct subset
sums, the first surviving vector has length at least
\(\sigma_0 3^{-n}\), and the total length of later vectors
is less than half its length. Thus distinct centers are
separated by at least \(\sigma_0 3^{-n}/2\), with no
rationality condition on the projected directions.
Choose \(0<\rho<\min\{1/100,\sigma_0 3^{-n}/8\}\), and use the radial bump
\[
 \chi({\bf u})=
 \begin{cases}
 \exp\!\big(1-(1-|{\bf u}|^2/\rho^2)^{-1}\big),& |{\bf u}|<\rho,\\
 0,& |{\bf u}|\ge\rho .
 \end{cases}
\]
It is smooth, nonnegative, bounded by \(1\), and its translated
supports at the subset centers are disjoint inside the core.
Add two common marker bumps centered at
\(m_1=(1/2,0)\), \(m_2=(0,3/4)\); their supports are disjoint
from each other and all subset bumps, and they also lie in the
core. With
\(\mathcal M_\epsilon({\bf x})=\epsilon\sum_{k=1}^2
   \chi({\bf x}-m_k)\),
set
\begin{align}
 T_+({\bf x})
 &=T_*({\bf x})+\mathcal M_\epsilon({\bf x})
       +\epsilon\!\!\sum_{|J|\ {\rm even}}\chi({\bf x}-a_J),\\
 T_-({\bf x})
 &=T_*({\bf x})+\mathcal M_\epsilon({\bf x})
       +\epsilon\!\!\sum_{|J|\ {\rm odd}}\chi({\bf x}-a_J),\\
 \psi_\pm({\bf x})&=\tfrac12|{\bf x}|^2-T_\pm({\bf x}),
 \qquad \kappa_\pm=\tfrac12\Delta\psi_\pm .
 \label{eq:finitepotentials}
\end{align}
In particular, each occupied patch carries the \emph{same}
delay bump, not a signed phase displacement. The parity signs
will occur only when the two amplitudes are subtracted.

Take \(0<\epsilon\le\min\{1/32,(2\|\Delta\chi\|_\infty)^{-1}\}\).
Because the patches are disjoint, \(|\kappa_\pm-\kappa_*|\le1/4\)
on them, and exterior to them \(\kappa_\pm=\kappa_*\).
The perturbations are compact smooth Laplacians, so the
total mass is unchanged. The distributional log identity
used above gives exactly the normalized physical
\(\psi_\pm\) from \(\kappa_\pm\), with no added constant; both
potentials share \(M_*\log r\) exteriorly. Their density
supports are the same centered disk, so any rigid map
relating them is orthogonal about its center. It must map
the supports of their differences from the radial
baseline to each other. The support of \(\Delta\chi\) is
the entire closed bump disk: its analytic restriction to
the open disk is nonzero, since \(\Delta\chi(0)=-4/\rho^2\).
Thus the connected components of the difference supports
are precisely the occupied disks. By radius and separation
from the switching centers, an orthogonal map would fix
both marker centers, hence be the identity. But
\(a_\varnothing=0\) is occupied only by the \(+\) lens.
The pair is nonrigid.

Use \(\tau_\pm=T_\pm-{\bf s}\cdot{\bf x}+|{\bf s}|^2/2\).
The Abel integrals exist by the same exterior estimate
given for \eqref{eq:fresnel}; in their difference only the
subset patches survive, with no contribution from either
the markers or the common exterior. At each patch put
\({\bf u}={\bf x}-a_J\) and use \(T_*=t_0\) exactly.
Define
\[
 C_\epsilon(w,{\bf s})
 =\int_{\mathbb R^2} e^{-iw{\bf s}\cdot{\bf u}}
            (e^{iw\epsilon\chi({\bf u})}-1)\,d^2{\bf u}.
\]
Each patch contributes the same nonlinear factor times its
planar translation phase. The exact full complex difference is
\begin{align}
 F_{\kappa_+}(w;{\bf s})-F_{\kappa_-}(w;{\bf s})
 &=\frac{w}{2\pi i}e^{iw(t_0+|{\bf s}|^2/2)}
       C_\epsilon(w,{\bf s})
        \sum_{J}(-1)^{|J|} e^{-iw{\bf s}\cdot a_J}\notag\\
 &=\frac{w}{2\pi i}e^{iw(t_0+|{\bf s}|^2/2)}
       C_\epsilon(w,{\bf s})
       \prod_{i=1}^n(1-e^{-iw{\bf s}\cdot v_i}).
 \label{eq:finprod}
\end{align}
The exponentials are not linearized. On \(L_i\) the
corresponding factor vanishes for every \(w>0\).
The measure \(\mathop{*}_{i=1}^n(\delta_0-\delta_{v_i})\) is the
signed switching component underlying this formula.
The discrete lattice zero-line-sum principle and its
binomial generating function are classical; see Hajdu and
Tijdeman \cite[Theorem~1]{ht}. Here real directions are
possible in the continuum, and the flat core, equal bump
amplitudes and positivity give an exact nonlinear lens
realization rather than merely a nullspace for a
linearized source response.

To check that there are no additional zeros in the stated
band and disk, use the exact identity
\[
 \frac{C_\epsilon(w,{\bf s})}{iw\epsilon}
   =\int\chi({\bf u})\int_0^1
    e^{iw(t\epsilon\chi({\bf u})-{\bf s}\cdot{\bf u})}
          \,dt\,d^2{\bf u}.
\]
The phase has magnitude at most \(2(\epsilon+\rho)<1/4\)
there, so the real part of the right-hand side is at least
\(\cos(1/4)\int\chi\). Also
\(|w{\bf s}\cdot v_i|\le2|v_i|<\pi\).
Using \((2/\pi)|t|\le|1-e^{-it}|\le |t|\) for \(|t|\le\pi\)
in \eqref{eq:finprod} gives, throughout this band and disk,
\begin{equation}
 |F_{\kappa_+}-F_{\kappa_-}|
 \ \ge\
 \frac{\epsilon\cos(1/4)\int\chi}{2\pi}
 \left(\frac2\pi\right)^n w^{n+2}\prod_{i=1}^n|{\bf s}\cdot v_i|.
 \label{eq:finbound}
\end{equation}
There is a companion upper bound with \(\cos(1/4)\) and
\((2/\pi)^n\) replaced by \(1\). To exhibit a source
neighborhood, choose \({\bf s}_*\) with \(|{\bf s}_*|=1/2\)
outside the prescribed lines and put
\(d_*=\min_i|{\bf s}_*\cdot\nu_i|>0\). Throughout the
square with center \({\bf s}_*\) and half-side
\(d_*/(4\sqrt2)\), one has \(|{\bf s}|\le1\) and
\(|{\bf s}\cdot\nu_i|\ge d_*/2\).
Substitution in \eqref{eq:finbound} gives an explicit positive
constant times \(\epsilon\) there. No uniformity in \(n\) or in
line separation is asserted.
\end{proof}

\section{Prior results and scope}

Meena \cite[Eqs.~(10)--(12) and Sec.~4.1]{meena} expresses
the amplification in terms of the delay-contour area
distribution and gives a particular monopole redistribution
for which the contour distribution and diffraction change.
Equal delay distributions for one source already imply
equal spectra in that representation. Here the stronger
fibrewise condition preserves the full calibrated response
for every collinear source at once with nonnegative
finite masses and a shared exterior potential. The separate
finite-line result realizes the classical switching principle
through a positive compact screen and the exact nonlinear delay
factor \eqref{eq:finprod}. These constructions do not contradict the specific broken monopole
example, imply that generic local redistributions are invisible, or use
the source and time
rescalings of a mass-sheet comparison.

Liesenborgs and De Rijcke \cite{ld} construct geometric-optics
monopole redistributions and generalized mass-sheet
degeneracies. Neither standard geometric degeneracy nor
shared image data alone are the claim here. The response
in \eqref{eq:onaxis} over an entire calibrated line is a
coherent-wave statement, and the transverse estimate
distinguishes this pair, not arbitrary projected masses.

A nonnegative finite surface density can be projected from
a nonnegative finite three-dimensional profile with a common
smooth normalized depth factor of small thickness. Choosing a
small angular scale at fixed distance ratios is compatible
with weak local gravity even at supercritical convergence.
These observations support the thin-lens setting and are
not an exact thick-lens or relativistic scattering result.
Transverse source diversity, where independently calibrated,
distinguishes these two particular profiles. We do not supply
a reconstruction theorem for a two-dimensional aperture or a
measurement scheme for varying a given source's direction.
In particular, the bound is not a present-day detector
sensitivity or baseline claim; intrinsic waveform, clock and
distance calibration are assumptions.

\section*{AI and data disclosures}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

No external datasets were used or generated.

\end{document}